\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}\newtheorem{corollary}[theorem]{Corollary}
\newenvironment{proof}{\par\smallskip\noindent\textit{Proof.} }{\hfill$\square$\par\smallskip}
\newcommand{\Pmin}{P^-}\newcommand{\PP}{\mathbb P}
\title{Record jumps in a two-point sieve at distance two}
\author{Hugejile Liang}\date{}
\begin{document}\maketitle
\begin{abstract}
We study the least $a\equiv5\pmod6$ for which $a(a+2)$ has no prime divisor up to a given threshold, excluding actual twin pairs. For primes $Y\le p\le2Y$ let $C$ count candidates with least factor $p$ and $p<a\le p^2+pH$, and $R$ those that set a record. We prove $C-R\ll_\eta YH^{2+\eta}/(\log Y)^4$ for $1\le H\le(\log Y)^3$. An earlier survivor forces an extra prime condition, with a separate quadratic condition for a competing square. The estimate gives an absolute saving for $H\le(\log Y)^{1-\epsilon}$ relative to $YH/(\log Y)^3$. Over the full range we give a lower bound of double logarithmic order for the number of records.
\end{abstract}
{\small\noindent\textit{2010 Mathematics Subject Classification.} 11N36, 11N25.\par
\noindent\textit{Keywords.} rough numbers, record values, sieve, prime factors.\par
\noindent\textit{Short title.} Record jumps in a two-point sieve.\par}

\section{Records and the square threshold}
The exceptional-set denominator below counts all primes. No density conclusion within the subsequence of triggers is required or obtained.
For integers $a\ge5$, $a\equiv5\pmod6$, put $K(a)=\Pmin(a(a+2))$, where $\Pmin$ denotes the least prime factor. For real $y\ge 3$ define
\[
 A_y=\min\{a:K(a)>y\},\qquad B_y=\min\{a: y<K(a)<a\}.
\]
The second sequence omits all actual twin pairs. Both minima exist. For instance, impose $a\equiv-1$ modulo the primorial through $y$ and $a\equiv0$ modulo a prime above $y$, taking $a$ sufficiently large. Our problem concerns one starting point, in contrast to the worst starting point in the paired Jacobsthal problem of Ziller and Morack~\cite{ZM}.

\paragraph{Exact dynamics.} A lower endpoint occurs as $A_y$ precisely when $K(a)$ is a strict prefix record (initial record threshold 3). It persists from the preceding record value up to, but excluding, $p=K(a)$. Call $p$ its trigger. All twins are records since $K(a)\le a$. A type I trigger has $p=a$ and both entries prime. All other triggers are type II, with $a\ge p^2-2$, since one entry is composite with no factor below $p$. These assertions use the fact that a composite entry of size at most $a+2$ has a prime divisor strictly less than $a$. If $r$ is the first prime above $y$, then
\begin{equation}\label{edge}
 B_y\ge r^2-2,\qquad B_y=r^2-2\quad\Longleftrightarrow\quad r^2-2\in\PP.
\end{equation}
Indeed $r^2-2\equiv5\pmod6$, and any composite below $r^2$ has a factor below $r$. If $u$ is a twin lower endpoint, a type II record strictly between $u$ and the next twin lower endpoint $v$ forces $v>u^2$. More precisely, the trigger must exceed $u$ and hence is at least $u+2$. If $v$ does not exist the same restriction applies to the first later record. The recurrence $a_{i+1}=A_{K(a_i)}$ skips all levels that leave the first pair unchanged.

\begin{theorem}\label{near}
Write $L=\log Y$. For $1\le H\le L^3$ and any fixed $\eta>0$ the number of primes $p\in[Y,2Y]$ for which there is \emph{any} $a$ satisfying
\[
 K(a)=p<a,\qquad a\le p^2+pH
\]
is
\begin{equation}\label{bound}
 \ll_\eta Y/L^2+YH^{1+\eta}/L^3.
\end{equation}
This applies in particular to type II records of $A$ and to every record of $B$ satisfying the displayed bound. Consequently the exceptional primes for $H=(\log p)^{2-\epsilon}$ have relative density zero in the primes, for each $0<\epsilon<2$.
\end{theorem}

\begin{proof}
Some composite entry is divisible by $p$ (a prime entry equal to $p$ is impossible here for large $Y$). Write that entry as $p(p+h)$, where $0\le h\le H+2$, $h$ even. The second factor is prime since it is below $p^2$ and has no prime factor below $p$. The opposite entry is $p(p+h)+s$, $s=\pm2$, with no prime divisor below $Y$. In fact this opposite entry must be prime. Otherwise it equals $(p+i)(p+j)$ for nonnegative even $i,j$, each at most $H+4$, by the same argument. Then $p(h-i-j)=ij-s$ forces $h=i+j$ and $ij=s$ as $(H+4)^2+2<p$. But $4\mid ij$.

For $h=0$ the only possible sign is $s=-2$ by reduction modulo 3. For each $h>0$ and either sign, sieve the polynomial
\[
 F(n)=n(n+h)(n(n+h)+s)
\]
on $[Y,2Y]$. For $h=0$ remove the repeated linear factor. With $\nu_\ell$ the number of roots modulo a prime $\ell$ and $z=Y^{1/100}$, a standard upper sieve gives
\[
 \ll Y\prod_{\ell\le z}(1-\nu_\ell/\ell).
\]
For details, a local obstruction gives zero, and otherwise use the large sieve with $Q=Y^{1/4}$ and squarefree weights $g(d)=\prod_{\ell\mid d}\nu_\ell/(\ell-\nu_\ell)$ supported on primes up to $z$. The large sieve~\cite{IK} divides $O(Y+Q^2)$ by $\sum_{d\le Q}g(d)$. In the unrestricted product measure proportional to $g(d)$ the expectation of $\log d$ is at most $4\log z+O(1)$, so at least half the mass is retained. This proves the stated estimate uniformly.

Put $D=h^2-4s$, a nonzero integer. At odd primes not dividing $h$ for $h>0$ we have $\nu_\ell=3+(D/\ell)$ by the quadratic formula, with no common roots between the quadratic and either linear factor. For $h=0$ the formula is $2+(8/\ell)$. At odd primes dividing nonzero $h$ we lose just one linear root. For $k=3$ if $h>0$, $k=2$ otherwise, the product is therefore
\[
 \ll (\log Y)^{-k}\exp\bigg(-\sum_{2<\ell\le z}\frac{(D/\ell)}{\ell}
       +\sum_{\ell\mid\max(1,h)}\frac{1}{\ell}\bigg).
\]
The second sum contributes a factor $\ll_\eta (1+h)^{\eta/2}$ by Mertens. For the first, if $D$ is a square the negative sum is nonpositive. Otherwise use the real nonprincipal character induced by the discriminant $4D$, of modulus $m=4|D|$. Fix $0<\rho<\min(1/8,\eta/8)$. Up to $Z=\exp(m^\rho)$ bound absolutely, costing a factor $O(m^\rho)$ by Mertens. Beyond $Z$, the Siegel--Walfisz theorem in character form~\cite{IK} with $m\le(\log t)^{1/\rho}$ and partial summation give $O_\rho(1)$ in the exponent, uniformly in $z$. This also works if $z\le Z$ by omitting the tail. Thus the factor from the character is $O_\eta((1+h)^{\eta/2})$. The constants may be ineffective. Sum over $h,s$ to obtain \eqref{bound}. Choose $\eta$ so that $(2-\epsilon)(1+\eta)<2$, and use the prime number theorem. For primes up to $X$ discard those below $\sqrt X$ at a cost $O(\sqrt X)$ and sum the dyadic estimates above it with $H=(\log(2Y))^{2-\epsilon}$. The logarithmic saving is uniform on these blocks.
\end{proof}

\begin{corollary}\label{int}
For every $0<\epsilon<3/2$ and all but $o(Y)$ integers $y\in[Y,2Y]$,
\[
 B_y>y^2+y(\log y)^{3/2-\epsilon}.
\]
The same inequality holds for $A_y$ on this set whenever its pair is not twin.
\end{corollary}
\begin{proof}
Put $H=(\log(2Y))^{3/2-\epsilon}$. A violation gives a prime $p=K(B_y)>y$ with $p^2\le y^2+yH+2$ and $B_y\le p^2+pH$. Thus $p-y\ll H$ and each such prime accounts for $O(H)$ cutoffs. Apply Theorem~\ref{near} on $[Y,2Y]$ and $[2Y,4Y]$. The bound is $O_\eta(YH/L^2+YH^{2+\eta}/L^3)=o(Y)$ for small enough $\eta$. If the first pair is not twin then $A_y=B_y$.
\end{proof}
The denominators here are all primes or all integer cutoffs. The argument does not bound the fraction among the actual triggers, which could themselves be sparse.

\section{Which near-square candidates actually set records?}
For a prime $p$ let $p_-$ be the preceding prime. Write $C(Y,H)$ for the number of pairs $(p,a)$ with $Y\le p\le 2Y$, $K(a)=p<a$ and $a\le p^2+pH$. Write $R(Y,H)$ for those also satisfying $a=B_{p_-}$. Several candidates may have the same $p$, but at most one is first at $p_-$. Thus $R$ counts actual records of the sequence omitting twins. The following estimate compares two counts without assuming an asymptotic for either.
\begin{theorem}
For $1\le H\le(\log Y)^3$ and every fixed $\eta>0$,
\[
 0\le C(Y,H)-R(Y,H)\ll_\eta YH^{2+\eta}/(\log Y)^4.
\]
In particular for $H\le(\log Y)^{1-\epsilon}$ with fixed $0<\epsilon<1$, the difference is $o(YH/(\log Y)^3)$. This is an absolute estimate. A relative asymptotic would require a lower bound on the candidates.
\end{theorem}
\begin{proof}
Since $K(a)=p$ and the thresholds are prime, the candidate is eligible at $p_-$ and removed at $p$. Hence a record at this trigger must already be first at $p_-$. For a missed record take $b=B_{p_-}<a$. Both entries at $b$ are free of prime factors below $p$, and at least one is composite. The near-square argument in Theorem~\ref{near} gives a composite entry $p(p+h)$ at $a$, with the other entry $p(p+h)+s$ prime. If $h=0$, the lower endpoint must be $p^2-2$, the smallest possible, so $h>0$. The lower endpoint is determined by the composite entry because its residue modulo six is either one or five.

Factor a composite entry at $b$ as $(p+i)(p+j)$ with $0\le i\le j\le H+4$. Both factors are prime since they are below $p^2$ and have no smaller prime factor than $p$. Since the entry is at most $p(p+h)+2$, we have $i+j\le h$. Unless $i=j=0$, some positive offset $u$ is strictly less than $h$. Indeed the only other possibility is $(0,h)$, which repeats the very same lower endpoint. Thus $p+u$ is an additional prime. For $i=j=0$ the other entry $p^2-2$ must be prime since it is below $p^2$ and free of factors below $p$.

For each $h,s$ we therefore sieve the three polynomials of Theorem~\ref{near} together with either $n+u$ for $0<u<h$ or $n^2-2$. In the linear case the new root is distinct outside the prime divisors of the nonzero integer $2u(h-u)(u^2-hu+s)$. Here $h,u$ are even, so $u(h-u)\ne s$. In the quadratic case the two new roots, counted as $1+(8/\ell)$ for odd primes, are separate from all previous roots outside divisors of
\[
 2(h^2-2)((2+s)^2-2h^2).
\]
This integer is nonzero for $h>0$. The last factor follows by imposing $n^2=2$ in $n^2+hn+s=0$.

There are at most six roots per prime. The large-sieve argument above still retains at least half the mass since $6/100<1/8$. Outside the indicated exceptional primes, if the added factor has $v$ roots at $\ell$ and the preceding union has $u_0$ roots, the local ratio is $1-v/(\ell-u_0)\le1-v/\ell$ whenever the preceding product is positive. Relative to the original local product the extra cost is $O_\eta((1+h)^{\eta/2}/\log Y)$ by Mertens and, in the quadratic case, boundedness of $\sum_{\ell\le z}(8/\ell)/\ell$ by the fixed-character prime number theorem. Indeed exceptional primes divide a nonzero integer of size $O((1+h)^4)$, and the product of their corrections $1+O(1/\ell)$ is $O_\eta((1+h)^{\eta/2})$. A full obstruction gives zero. Use the preceding three-factor bound with exponent $\eta/2$ and sum over the $O(H^2)$ choices. Each prime counted for a fixed $h,s$ determines $a$, so the estimate counts missed pairs even when several have the same trigger.
\end{proof}
The comparison is specific to $B$. A smaller twin pair would obstruct an $A$ record without supplying a competing composite factorization.

\paragraph{Finite illustration.} For primes from 101 through 2000 and $H=40$, enumeration gives 409 candidate pairs and 173 records. For example $11411+2=101\cdot113$, so $11411$ has trigger 101. But $10607=103^2-2$ is already eligible at the preceding prime 97 and has the larger trigger 103. The fixed finite window illustrates the subtraction and does not test the asymptotic small-window regime.

\section{How often the non-twin record must change}
The upper estimates near a square say little about the existence of records. A wider range permits a lower bound. The argument uses a standard distribution estimate for a convolution of two prime sequences, proved here in the balanced case.
\begin{theorem}
For each $\epsilon>0$ and all sufficiently large $y$, $B_y\le y^{4+\epsilon}$. If $J(X)$ counts distinct values of $B_y$ at most $X$ for $y\ge3$, then
\[
 \liminf_{X\to\infty}\frac{J(X)}{\log\log X}\ge\frac1{\log 2}.
\]
\end{theorem}
\begin{proof}
Fix $0<\eta<\min(1,\epsilon/2)$, set $M=y^{2+\eta}$, and choose $0<\theta<1$ with $(2+\eta)(1-\theta)>2$. Write $D=M^{1-\theta}$ and let $\mathcal P$ be the primes in $(M,2M]$, of cardinality $N$. For odd $d\le D$ let $r_d$ be the number of ordered pairs $p,q\in\mathcal P$ with $pq\equiv-2\pmod d$, minus $N^2/\varphi(d)$. We claim for every fixed $A>0$ that
\[
 \sum_{d\le D,\ 2\nmid d}|r_d|\ll_{A,\theta} M^2(\log M)^{-A}.
\]
Orthogonality bounds the error in absolute value by the sum of $|\sum_{p\in\mathcal P}\chi(p)|^2/\varphi(d)$ over nonprincipal characters. Inducing from conductor $f$ does not change this prime sum since $d<M$. The total weight of a primitive character of conductor $f$ is at most $O(\log(2D)/\varphi(f))$, by $\varphi(fh)\ge\varphi(f)\varphi(h)$ and $\sum_{h\le D}1/\varphi(h)\ll\log(2D)$ (expand $h/\varphi(h)=\sum_{b\mid h}\mu^2(b)/\varphi(b)$). For $1<f\le(\log M)^{A+4}$ use Siegel--Walfisz~\cite{IK} with saving $(\log M)^{-A-5}$ in each prime sum. On a remaining dyadic range $F<f\le2F$ the multiplicative large sieve~\cite{IK} bounds the contribution by
\[
 \ll \frac{\log(2D)}{F}(M+4F^2)N.
\]
Summing the two geometric series proves the claim.

Sift the multiset $pq+2$ by odd primes through $y$. Its local density is $1/(\ell-1)$, satisfying the dimension-one product condition by Mertens. The lower linear sieve of \cite[Theorem 2.10]{L} with $z=\lfloor y\rfloor+1/2$ has $\log D/\log z$ tending to a constant greater than two. Choose its approximation error sufficiently small. Its coefficients are bounded in terms of that choice, so the claim with $A=5$ leaves $\gg_\eta M^2/(\log M)^3$ ordered pairs. Avoiding three forces $pq\equiv5\pmod6$. Each $pq$ is composite with $K(pq)>y$ and $pq\le4M^2\le y^{4+\epsilon}$ eventually.

List the successive distinct values as $b_j$, with triggers $p_j=K(b_j)$. They are unbounded by \eqref{edge}. At the change $b_{j+1}=B_{p_j}$ and $p_j^2\le b_j+2$. Hence for each fixed $\epsilon>0$ eventually $b_{j+1}\le b_j^{2+\epsilon}$. Taking two logarithms and summing up to $b_{J(X)+1}>X$ gives the result on letting $\epsilon$ decrease to zero. This counts actual changes over the full range and supplies no lower bound in the near-square window.
\end{proof}

\section{A comparison for the first survivor}
For every fixed $0<b<2/7$ one has $A_y\le 2y^{1/b}$ for sufficiently large $y$. Indeed take $x=y^{1/b}$ and sift $p+2$ for primes $x<p\le2x$ by odd primes up to $x^b$. With a strict sieve convention $p<z$, set $z=\lfloor x^b\rfloor+1/2$. This removes precisely the primes up to $x^b$ and changes the sieve parameter by $o(1)$. The local density $1/(l-1)$ at odd primes $l$ has dimension one and the product is of order $1/\log x$. Choose $\delta>0$ with $(4/7-\delta)/b>2$. The well-factorable linear lower sieve and the distribution estimate in \cite[Theorems 2.2 and 2.10]{L} at level $x^{4/7-\delta}$ give a positive lower function and negligible remainder for the fixed class $-2$ on odd moduli. Here is the support detail. Write $D=x^{4/7-\delta}$ and fix a sufficiently small sieve accuracy $\xi>0$. Restrict the weights to numbers all of whose prime factors are odd and below $z$. This indicator is completely multiplicative, so it can be applied to both factors in every convolution defining well-factorability. Apply the progression estimate to the resulting components at $2x$ and $x$ and subtract.

To return to squarefree moduli use the construction in \cite[(5.6), (5.15), (5.17)]{L}. Write $D_*$ for the internal box parameter in that construction, to distinguish it from the distribution level $D$. The small-prime part divides $P(u)$ with $u=D_*^{\xi^2}$. Each box has lower endpoint at least $u$ by (5.6), and its prime variables exceed their lower endpoints by (5.15). This support property passes to the sum (5.17). For fixed accuracy the internal parameter is a fixed positive power of the level (the enlargement of the level in the box construction is by a fixed power). Thus $u\ge D^\kappa$ for some fixed $\kappa=\kappa(\xi)>0$. Hence every nonsquarefree modulus still contributing is divisible by $l^2$ for some prime $l>D^\kappa$. The combined coefficients are $O_\xi(1)$ by \cite[Theorem 2.10]{L}, since the decomposition with one factor of level one bounds each component by one. With the trivial progression error $O(x\log(2x)/d+1)$ the cost of these moduli is
\[
 \ll_\xi x\log(2x)\log(2D)\sum_{l>D^\kappa}l^{-2}+D=o(x/\log^2 x).
\]
This uses the support of the combined weight and requires no preservation of well-factorability under multiplication by $\mu^2$. The class $-2$ is a unit on these moduli. Take the accuracy small enough that the approximation error is below half the positive lower factor. Avoidance of three forces $p\equiv5\pmod 6$. Thus $\gg_b x/(\log x)^2$ possible lower endpoints survive. This comparison does not locate the first one among them.

\section{Records in a finite search}
\paragraph{Numerical illustration.} The file \texttt{records.py} scans all $a\le10^7$ in the indicated progression. There are 58,979 records for $A$, all type I, and 278 records for $B$. These are two different experiments. Examples of (lower endpoint, trigger) are
\begin{center}
\begin{tabular}{rll}\hline
$y$ & $A$ & $B$\\\hline
7 & $(11,11)$ & $(167,13)$\\
31 & $(41,41)$ & $(1367,37)$\\
100 & $(101,101)$ & $(10607,103)$\\
1000 & $(1019,1019)$ & $(1026167,1013)$\\
3000 & $(3119,3119)$ & $(9126041,3001)$\\\hline
\end{tabular}
\end{center}
The $B$ column deletes twins by definition. It does not simulate a proof by contradiction. No finite computation here verifies the asymptotic estimates.

\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data availability.} The mathematical arguments are given in the text. Supporting computational material is supplied separately.


\begin{thebibliography}{99}
\bibitem{IK} H. Iwaniec and E. Kowalski, \emph{Analytic Number Theory}, AMS Colloquium Publications 53 (2004), for the large sieve and the Siegel--Walfisz theorem.
\bibitem{L} J. D. Lichtman, A modification of the linear sieve, and the count of twin primes, arXiv:2109.02851v2, Theorems 2.2 and 2.10.
\bibitem{ZM} M. Ziller and J. F. Morack, Divisibility in paired progressions, Goldbach's conjecture, and the infinitude of prime pairs, arXiv:1706.00317v1, Conjecture 5 and Theorem 4.1.
\end{thebibliography}
\end{document}